\documentclass[a4paper,runningheads,envcountsame]{llncs}
\usepackage[a4paper,margin=25mm,headheight=12pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Counting short vectors in weakly stable lattices and the (non-)extremality of Z\string^n},
  pdfauthor={Thijs Laarhoven},
  pdfsubject={Research note on reverse Minkowski inequalities and lattice point counts},
  pdfkeywords={stable lattices, lattice point counting, Riesz means, reverse Minkowski}
}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\cR}{\mathcal R}
\allowdisplaybreaks[1]
\begin{document}
\title{\texorpdfstring{Counting short vectors in weakly stable lattices\\
and the (non-)extremality of $\mathbb Z^n$}{Counting short vectors in weakly stable lattices and the (non-)extremality of Z\string^n}}
\titlerunning{Counting short vectors in weakly stable lattices}
\author{Thijs Laarhoven}
\authorrunning{T. Laarhoven}
\newcommand{\notedate}{19 December 2026}
\date{\notedate}
\institute{\notedate}
\maketitle

\begin{abstract}
A lattice is weakly stable if every nonzero sublattice has covolume
at least one in its span. Let $M_n(R^2)$ denote the maximum number
of lattice points in a closed ball of radius $R$, taken over all
weakly stable lattices in $\R^n$ and all centres. We prove that
$M_n(R^2)=\Theta_R(n^{\lfloor R^2\rfloor})$ as $n\to\infty$ for
every fixed $R\ge0$. For each fixed integer $p\ge1$, we prove the
sharper estimate $M_n(p)=2^p n^p/p!+O_p(n^{p-1})$.
The integer lattice attains the leading term. At squared radius two
we construct a stable lattice with $14(n-4)$ more points than $\Z^n$
in the centred ball.
Our proof compares truncated power sums using variations of the
lattice and a Stein identity. We extend the asymptotically sharp
comparison at integer squared radii to $p\le 0.91\log\log n$.
For the unit ball with arbitrary centre we obtain an exact maximum
of $2n+8$ for sufficiently large $n$ and describe the transition
as the squared radius approaches one from below.
\end{abstract}

\noindent\hspace*{1cm}\begin{minipage}{\dimexpr\linewidth-2cm\relax}
\small
\textbf{AI disclaimer.} This note, its proofs and the accompanying
scripts were generated by AI. The results and proofs have not been
independently verified or formally validated in~Lean.
\end{minipage}\par

\section{Introduction}\label{intro}
The integer lattice has $2n$ vectors of length one and
$4\binom n2$ of squared length two. Including the origin, the
closed ball of radius $\sqrt 2$ therefore contains $1+2n^2$ points.
Can a lattice whose sublattices all have covolume at least one contain more? In dimension
five a half-integer shift between successive layers raises the count
from $51$ to $65$. Does optimizing the lattice and the centre
also change the leading term as $n$ tends to infinity?

We call a full-rank lattice $L\subset\R^n$ \emph{weakly stable} if
$\det J\ge1$ for every nonzero sublattice $J$, where $\det J$ denotes
its covolume in its span. We call $L$ \emph{stable} if also $\det L=1$. Write
\[
 N_{L+u}(R)=\#\{v\in L+u:\norm v\le R\},\qquad
 M_n(B)=\sup_{L,u}N_{L+u}(\sqrt B),
\]
where the supremum is over weakly stable lattices and arbitrary
translations. It is attained since the counts are integers and
separation by one makes them bounded in each fixed dimension.
We count the origin when present. A centred count means $u=0$.
All balls are closed and all logarithms are natural.

\subsection{Main results}
\begin{theorem}\label{count}
Fix $B\ge0$ and let $p=\lfloor B\rfloor$. Then
\[
 M_n(B)=\Theta_B(n^p).
\]
For each positive integer $p$,
\begin{equation}\label{integer}
 M_n(p)=2^p\binom np+O_p(n^{p-1})
       =\frac{2^p}{p!}n^p+O_p(n^{p-1}).
\end{equation}
Both conclusions hold with the same leading coefficient in
\eqref{integer} if the supremum is restricted to centred balls.
The lower bounds already hold for the stable lattice $\Z^n$.
\end{theorem}
The implied constants for nonintegral $B$ need not stay bounded as
$B$ approaches the next integer. The conclusion concerns the optimal
uniform upper bound, since individual lattices may have far fewer points.

\begin{theorem}\label{endpoint}
For all sufficiently large $n$,
\[
 M_n(1)=2n+8.
\]
The maximizer is unique up to orthogonal transformations of the
translated lattice, and is given in \eqref{example} with translation
$(w,0)$. For centred balls of radius one the maximum is $2n+1$
for every $n$.
\end{theorem}

\noindent
Section~\ref{sec:xb-window} also identifies the limit of
$M_n(1-\gamma/n)/n$ for every fixed $\gamma\ge0$. The limit stays
at two until $\gamma=\log 4$ and decreases strictly thereafter.

\subsection{When the integer lattice is extremal}
The counterexample in Section~\ref{counts} concerns the unweighted
count. For a family of weights that vanish at the boundary, the
integer lattice instead gives an exact upper bound.
Write $x_+=\max(x,0)$ and define the Riesz mean
\[
 \cR_k(L+u,T)=\sum_{v\in L+u}(T-\norm v^2)_+^k .
\]
\begin{theorem}\label{riesz}
Let $A\ge1$. For every integer
\[
 k\ge k_0(A):=1+\left\lceil 16384 A^4\exp(2\pi e A)\right\rceil
\]
and every $0\le T\le A$, every weakly stable $L$ satisfies
\[
 \cR_k(L+u,T)\le\cR_k(\Z^n,T).
\]
If $T>1$, equality holds precisely for orthogonal images of
$\Z^n$ with $u\in L$. For $0<T\le1$ it holds exactly when $u\in L$.
\end{theorem}
This large sufficient order is chosen for a short explicit proof.
It is independent of the dimension. Taking $T=p+1$ makes the test function vanish
at the first integer above $p$, so only the first $p+1$ shells
of $\Z^n$, including the origin, can contribute.

\paragraph{Context.}
The reverse Minkowski literature studies Gaussian masses, inverse
powers and short-vector counts under sublattice conditions
\cite{ERS,LRR,RSD,integral}. For comparison, the shell bound of Regev and Stephens-Davidowitz
\cite{integral} for an integral lattice at positive integer squared
radius $p$ is $2\binom{n+2p-2}{2p-1}$. Every integral lattice
is weakly stable, because each Gram determinant is a positive
integer. Theorem~\ref{count} bounds the size of this shell by
$2^p\binom np+O_p(n^{p-1})$. The leading term is sharp even
within the integral class, by the vectors of support $p$ in $\Z^n$.
For fixed $p\ge2$ the exponent drops from $2p-1$ to $p$.
Our proof uses the strongly log-concave lift of Letwin, Reis and
Rothvoss \cite{LRR}. Section~\ref{lift} recalls its construction.
Following the inner-product approach of Liu~\cite{Liu}, we use a
Stein kernel to compare characteristic functions. The maximization
problem supplies the discrete distribution. Orthogonality of the
exponentials indexed by the translate then bounds the same
characteristic functions via Bessel's inequality.

\paragraph{Structure of the proof.}
Section~\ref{counts} deduces Theorem~\ref{count} from
Theorem~\ref{riesz} and gives the counterexample.
In Section~\ref{fixed} we use stationarity to exclude interior
maxima with a nonzero contributing point. A decomposition along
a sublattice of determinant one then proves the comparison.
Sections~\ref{growth} and~\ref{quintic-disk} extend it to
growing squared radii, giving an asymptotically sharp count
for integers $p\le0.91\log\log n$. Only this extension uses the
additional geometric inputs from \cite{KLS,SW}.
Sections~\ref{sec:transition}--\ref{sec:xb-window} study the unit
ball, its extremizers and the transition below radius one.

\section{Sharp counting bounds at fixed radii}\label{counts}

\subsection{From the Riesz comparison to counts}
Given $B\ge0$, let $p=\lfloor B\rfloor$.
Assuming Theorem~\ref{riesz}, take $A=T=p+1$ and $k=k_0(p+1)$.
Only squared lengths $j\le p$ contribute on $\Z^n$. If $a_j(n)$
denotes their multiplicity, we obtain the explicit bound
\begin{equation}\label{finite}
 N_{L+u}(\sqrt B)\le
 \frac{\sum_{j=0}^p a_j(n)(p+1-j)^k}{(p+1-B)^k}.
\end{equation}
Indeed, every counted point contributes at least $(p+1-B)^k$.
There are $2^j\binom nj$ vectors of squared norm $j$ with exactly
$j$ nonzero coordinates. All other vectors on this shell have
smaller support, with bounded entries for fixed $j$. Thus
$a_0(n)=1$ and $a_j(n)=2^j\binom nj+O_j(n^{j-1})$ for $j\ge1$.
At $B=p$ the coefficient of $a_p(n)$ in \eqref{finite} is one.
For the matching lower bounds, count the vectors of support $p$
with entries $\pm1$ in $\Z^n$. This proves Theorem~\ref{count}.

\paragraph{Normalization.}
For a general full-rank lattice put
$\alpha=\min_{J\ne0}(\det J)^{1/\rank J}$, where $J$ ranges over
sublattices. Apply the result to $\alpha^{-1}L$ and the rescaled
translate with $B=R^2/\alpha^2$. Thus the relevant parameter is
the square of the radius divided by $\alpha^2$.
A lower bound on the full determinant alone gives no such control,
as shown by the diagonal lattice with scales $\epsilon,\epsilon^{-1}$
in dimension two.

\subsection{A counterexample to exact extremality}
For $n\ge4$ put $h=n-4$, $w=(1/2,1/2,1/2,1/2)$ and
\begin{equation}\label{example}
 L_n=\{(z+(\textstyle\sum_i m_i)w,m):z\in\Z^4,\ m\in\Z^h\}.
\end{equation}
This lattice has determinant one and is stable. For any sublattice
the kernel of projection onto the last $h$ coordinates and its image
are integer lattices in their spans. The sublattice volume is at least
the product of those two volumes, as is seen by successively taking
orthogonal projections of a basis adapted to the kernel.

Consider $L_n+(p w,0)$. At $\norm m^2=p$ its four-dimensional
fibre is centred because $\sum_i m_i\equiv\norm m^2\bmod 2$.
At $\norm m^2=p-1$ that fibre is $\Z^4+w$, with exactly sixteen
points of squared length at most one, compared with nine for $\Z^4$.
All lower layers change the count by $O_p(n^{p-2})$ for $p\ge2$.
Consequently, for each fixed $p\ge2$,
\[
 N_{L_n+(p w,0)}(\sqrt p)-N_{\Z^n}(\sqrt p)
 =7\cdot 2^{p-1}\binom{n-4}{p-1}+O_p(n^{p-2}) .
\]
For $p=1$ the same fibre count gives
$N_{L_n+(w,0)}(1)=16+2(n-4)=2n+8$.
For even $p$ we have $(pw,0)\in L_n$, so the example is centred.
At $p=2$ the bottom fibre is also centred, and the counts are
\begin{equation}\label{example-two}
 N_{\Z^n}(\sqrt2)=1+2n^2,\qquad
 N_{L_n}(\sqrt2)=1+2n^2+14(n-4).
\end{equation}
Thus for $n\ge5$ even the centred count can exceed that on $\Z^n$.
The error term in \eqref{integer} has the correct order in general.
The extra points here all come from the $2(n-4)$ fibres with
$\norm m^2=1$, each contributing seven additional points.

\section{Proof of the Riesz comparison}\label{fixed}

\subsection{Variations at an interior maximum}\label{interior}
Fix $0<T\le A$ and $k\ge k_0(A)$. Suppose a stable lattice $L$
of rank $d\ge2$ and a translate $L+u$ give a local maximum of
$\cR_k$ under arbitrary translations and small determinant-one
linear changes of the entire configuration. We will show that
there cannot be a nonzero point strictly inside the support.

Suppose such a point exists. On $L+u$ put the probability law
\[
 p_v=\frac{(T-\norm v^2)_+^{k-1}}{\cR_{k-1}(L+u,T)},\qquad
 X\sim p,\quad R=\norm X^2,\quad m=\E R>0 .
\]
Translation stationarity and the first variation along
$\exp(sH/2)$ for symmetric traceless $H$ give
\begin{equation}\label{iso}
 \E X=0,\qquad \E XX^\top=(m/d)I .
\end{equation}
The derivatives are finite sums locally, and $k>2$ permits two
derivatives at the edge of the support. The second derivative
in the same direction is nonpositive. Dividing by $k\cR_{k-1}$
gives
\begin{equation}
 (k-1)\E\frac{(X^\top H X)^2}{T-R}\le \E X^\top H^2X,
 \qquad
 \E(X^\top H X)^2\le\frac{T m}{(k-1)d}\tr(H^2).
 \label{quad}
\end{equation}
Here and below expectations involving $1/(T-R)$ are taken only
on the positive support. Summing over an orthonormal basis of the
traceless symmetric matrices, with the trace inner product, gives
\[
 (1-1/d)\E R^2\le\frac{Tm}{(k-1)d}\frac{(d-1)(d+2)}2 .
\]
Indeed the traceless projection of $XX^\top$ has squared norm
$(1-1/d)R^2$. If $X'$ is an independent copy of $X$, separation
of the translate gives
\[
 2m=\E\norm{X-X'}^2\le\E\norm{X-X'}^4
 =2\E R^2+(2+4/d)m^2\le6\E R^2 .
\]
Combining these estimates and using $d+2\le2d$ yields
\begin{equation}\label{large}
 d\ge (k-1)/(3T).
\end{equation}

\subsection{A continuous representative and a Stein kernel}
By \cite[Theorem 1.1]{LRR}, applied to $L^*$, there exists a symmetric
random vector $Y$ whose projection modulo $L^*$ is uniform and
whose density is $(2\pi/e)$-strongly log-concave.
The Brascamp--Lieb inequality gives the Poincar\'e bound
$\Var g(Y)\le b\,\E\norm{\nabla g(Y)}^2$ with $b=e/(2\pi)$.
In particular $\Cov(Y)\preceq b I$. Set $b_0=\E\norm Y^2/d\le b$.
There is a matrix $\tau(Y)$ with
\begin{equation}\label{stein}
 \E[Y g(Y)]=\E[\tau(Y)\nabla g(Y)],\quad
 \E\norm\tau_{\HS}^2\le b^2d,\qquad
 \Var(\norm Y^2)\le4b^2 d .
\end{equation}
For each row use Riesz representation of
$\nabla g\mapsto\E[Y_i g(Y)]$ on the closed span of gradients
in $L^2$. Its norm is at most $(b\E Y_i^2)^{1/2}$ by centering,
Cauchy--Schwarz and Poincar\'e. The variance estimate is the
Poincar\'e inequality applied to $\norm Y^2$. The identities hold
also for complex tests by linearity.

\paragraph{A change of weights.}
Let $\nu_v=\norm v^2p_v/m$. This probability law discards the point
zero when it is present. For $v\ne0$, testing \eqref{iso} along
$v/\norm v$ gives $\nu_v\le1/d$. Write
\[
 \phi_v(s)=\E_Y\exp(\ii s\langle v,Y\rangle),\qquad r_v=\norm v^2.
\]
The functions $\exp(2\pi\ii\langle v,Y\rangle)$ for $v\in L+u$
are orthonormal because their frequency differences lie in $L$ and
$Y$ is uniform modulo $L^*$. Applying Bessel to the constant
function and then Cauchy--Schwarz yields
\begin{equation}\label{endpoint-Bessel}
 \E_{v\sim\nu}|\phi_v(2\pi)|\le 1/\sqrt d .
\end{equation}
This avoids requiring any individual exponential to have mean zero.

\subsection{The characteristic function at a lattice frequency}
Take $X,Y$ independent. With
$D_v=\E_Y|v^\top\tau v-r_v\tr(\tau)/d|$, the traceless estimate
\eqref{quad} and \eqref{stein} yield
\[
 \E_{v\sim p}D_v^2\le b^2 Tm/(k-1),\qquad
 \E_{v\sim\nu}D_v\le bT/\sqrt{k-1}.
\]
For the first inequality apply Jensen and take the traceless
symmetric part of $\tau$ at each $Y$. For the second use
$\E R^2\le Tm$. Differentiating and applying \eqref{stein} gives
\[
 \phi_v'(s)=-s\,\E_Y[v^\top\tau v\,\exp(\ii s\langle v,Y\rangle)] .
\]
Applying the same identity row by row to
$Y_j\exp(\ii s\langle v,Y\rangle)$ and summing gives
\[
 \left|\E_Y[(\tr\tau-db_0)\exp(\ii s\langle v,Y\rangle)]\right|
 \le 2b\sqrt d+|s|\E_Y|Y^\top\tau v|.
\]
Set $W_v=\E_Y|Y^\top\tau v|$. Cauchy--Schwarz and isotropy imply
\[
 \E_{v\sim p} W_v^2
 \le \E\norm Y^2\,\E_{X,Y}\norm{\tau X}^2\le b^3dm,
 \qquad
 \E_{v\sim\nu} W_v\le b^{3/2}\sqrt{dT}.
\]
For $0\le s\le 2\pi$ it follows that
\[
 |\phi_v'(s)+s b_0r_v\phi_v(s)|
 \le s\left[D_v+\frac{r_v}d\big(2b\sqrt d+2\pi W_v\big)\right].
\]
Variation of constants from $\phi_v(0)=1$ and the fact that the
integrating kernel $\exp(-b_0r_v((2\pi)^2-s^2)/2)$ is at most one
give, after averaging and using \eqref{endpoint-Bessel},
\begin{align*}
 \exp(-\pi e T)
 &\le \E_{v\sim\nu}\exp(-2\pi^2 b_0r_v)\\
 &\le \frac{1+2\pi^2 bT(2+2\pi\sqrt{bT})}{\sqrt d}
        +\frac{2\pi^2 bT}{\sqrt{k-1}}\\
 &\le \frac{121 A^2}{\sqrt{k-1}}<\exp(-\pi e A).
\end{align*}
The last line uses \eqref{large}, $2\pi^2b=\pi e<9$,
$2\pi\sqrt b<5$, $A\ge1$ and the chosen order.
This contradiction proves the assertion about interior maxima.

\subsection{Reduction to the integer lattice}\label{reduce}
\paragraph{Rank one.}
First consider $\Z+u$, $|u|\le1/2$. Let
$f(x)=(1-x^2/T)_+^k$. For $u^2\ge T$ the sum vanishes.
Otherwise the central term decreases by at least $u^2/T$
between zero and $u$. Put $h(u)=\sum_{j\ne0} f(j+u)$.
It is even and for $|u|\le1/2$ we have
\[
 h''(u)\le
 (2\sqrt A+2)\,\frac{4k^2}{T}\exp(-(k-2)/(4A)).
\]
Indeed $|j+u|\ge1/2$ and the positive term in $f''$ is
$4k(k-1)(x^2/T)(1-x^2/T)_+^{k-2}/T$ on the support.
The right side is strictly below $2/T$. For example,
$\exp(-x)\le 24/x^4$ for $x>0$ and $k-2\ge k/2$
bound the right side times $T$ by
$16\cdot24\cdot8^4 A^{9/2}/k^2<2$.
Taylor's theorem now gives strict loss for every $u\ne0$.

\paragraph{Splitting.}
Proceed by induction on dimension, proving the comparison
for all $0\le T\le A$ at the same $k$. The case $T=0$ is immediate.
Let $J=L\cap W$ be a primitive section with $W=\operatorname{span}J$
and $0<\rank J<d$. If $Q$ is the projection of
$L$ onto $W^\perp$, each fibre over $y\in Q+u_\perp$ is a translate
of $J$, with remaining squared-radius budget $T-\norm y^2$.
If both lattices are weakly stable, the induction hypothesis gives,
with $r=\rank J$,
\begin{align*}
 \cR_k(L+u,T)
 &\le \sum_{y\in Q+u_\perp}\sum_{a\in\Z^r}
       (T-\norm y^2-\norm a^2)_+^k\\*
 &\le \sum_{a\in\Z^r}\sum_{z\in\Z^{d-r}}
       (T-\norm a^2-\norm z^2)_+^k=\cR_k(\Z^d,T).
\end{align*}
The second step is the same comparison on the quotient for each
remaining budget $T-\norm a^2$. In particular the smoothing order
is unchanged. Budgets at or below zero always give zero.

For stable $L$, a nonzero proper primitive section of determinant
one has a stable
quotient by multiplicativity of covolumes on lifting sublattices.
If no such section exists, arbitrary small determinant-one
changes are allowed. In each proper rank the exterior power of $L$ is discrete,
so the section covolumes in that rank have a uniform gap above one. A maximum exists by
Mahler compactness of the stable locus and compactness of the
translation parameter modulo the lattice. For $d\ge2$ an interior
maximum has no nonzero point in the open support by
the preceding argument. Its sum is at most $T^k$, which proves the
comparison in that case.

For a general weakly stable lattice choose a nonzero section of
minimum root determinant $\alpha=(\det J)^{1/\rank J}$.
A minimizer exists by exterior-power discreteness and is primitive.
The quotient has all root determinants at least $\alpha$ by lifting,
so a proper minimizer allows the splitting argument.
If the minimizer is the entire lattice, divide the lattice and the
translation by $\alpha\ge1$ and use the stable case.
This includes the rescaling for rank one.

\paragraph{Equality.}
For $0<T\le1$ the sum on $\Z^d$ equals $T^k$ and a centred translate
attains it. In the splitting argument equality in the quotient
comparison at $a=0$ forces $u_\perp\in Q$, and then equality in
the fibre at zero forces $u\in L$. The interior case and the
rank-one calculation give the same condition.
For $T>1$ an interior maximum in dimension at least two is impossible
since the sum on $\Z^d$ exceeds $T^k$. Equality in the two comparisons
at $a=0$ and $y=0$ forces both factors to be isometric to integer lattices and the translate
to contain zero. The fibres over a unit basis of the quotient must
also contain their zero sections, since $T-1>0$. Thus the quotient
basis has lifts perpendicular to $J$ and the splitting is orthogonal.
Rescaling by $\alpha>1$ strictly increases any nonzero contributing
term. This proves Theorem~\ref{riesz}.

\subsection{Construction of the continuous lift}\label{lift}
For clarity we recall the part of the proof of Letwin, Reis and
Rothvoss \cite{LRR} needed in Section~\ref{fixed}. This also
makes clear that the fixed-radius theorem uses no slicing estimate.
The classical Brascamp--Lieb variance inequality \cite{BL} gives
the stated Poincar\'e constant once the Hessian bound is proved.

Let $\Lambda^*$ be weakly stable, so $\det\Lambda\le1$.
For a positive semidefinite $A$ put $E=\operatorname{im}A$ and
\[
 \rho_A(x)=
 \begin{cases}
 \exp(-\pi\langle x,(A|_E)^{-1}x\rangle),&x\in E,\\
 0,&x\notin E .
 \end{cases}
\]
Use the usual zero-dimensional convention at $A=0$, so that
$\rho_0(0)=1$. Maximize over $A\succeq0$ the function
\[
 g(A)=\log\sum_{x\in\Lambda}\rho_A(x)-\tr(A)/(2e).
\]
It is upper semicontinuous because the quadratic form extended by $+\infty$
off the image is $\sup_y(2\langle x,y\rangle-\langle y,Ay\rangle)$.
On bounded sets of matrices the summands are dominated by a summable
Gaussian. As $\tr A\to\infty$ the sum grows at most polynomially in
$\tr A$, by comparison to the scalar matrix $(\tr A)I$ and Poisson
summation. A maximum therefore exists. At $eI$ the sum exceeds
$e^{d/2}/\det\Lambda$ by Poisson summation, so the maximum is
positive and $E\ne0$.

At a maximizer, $\Gamma=\Lambda\cap E$ spans $E$. Otherwise restrict
the inverse quadratic form on $E$ to $\operatorname{span}\Gamma$,
invert there, and extend by zero on the complement. This preserves
the sum and strictly lowers the trace, since the new matrix on the
smaller span is the Schur complement of the discarded block.
Now work in $E$ and write $A$ for the positive definite restriction.
Stationarity in every symmetric direction gives
\[
 \pi A^{-1}\Cov(D_0)A^{-1}=I/(2e),
\]
where $D_x$ is the probability law proportional to $\rho_A$ on $x+\Gamma$.
With $Z(x)=\sum_{v\in\Gamma}\rho_A(x+v)$ put
$f(x)=\rho_A(x)/(\det\Gamma\,Z(x))$.
Its periodization is $1/\det\Gamma$, so it is an even probability
density uniform modulo $\Gamma$.

Direct differentiation gives
\[
 \nabla^2(-\log f)(x)=4\pi^2 A^{-1}\Cov(D_x)A^{-1}
 \succeq 4\pi^2 A^{-1}\Cov(D_0)A^{-1}=(2\pi/e)I.
\]
To see the inequality, the parallelogram identity writes $Z(x)Z(y)$
as the inner product of two vectors indexed by
$c\in(\tfrac12\Gamma)/\Gamma$. Their entries are the masses with
matrix $A/2$ of the cosets $\Gamma+c+(x+y)/2$ and
$\Gamma+c+(x-y)/2$. The squared norms are respectively
$Z(x+y)Z(0)$ and $Z(x-y)Z(0)$. Cauchy--Schwarz gives
$Z(x)^2Z(y)^2\le Z(x+y)Z(x-y)Z(0)^2$. Differentiating the
logarithmic inequality twice in $y$ at zero gives
$\nabla^2\log Z(x)\succeq\nabla^2\log Z(0)$, as required.

If $E$ is proper, project $\Lambda$ onto $E^\perp$.
The projected lattice has weakly stable dual $\Lambda^*\cap E^\perp$.
Use induction there and take independent representatives in the
two orthogonal spaces. Their joint density keeps the Hessian bound.
For each nonzero frequency $\xi\in\Lambda^*$ the projection
of $\xi$ onto $E$ belongs to $\Gamma^*$. If this projection is
nonzero, the first factor has zero Fourier coefficient there.
Otherwise $\xi$ is a nonzero dual frequency of the projected
lattice, and the second factor has zero Fourier coefficient.
This proves uniformity modulo $\Lambda$ and
completes the construction.

\section{Counting at growing radii}\label{growth}
The explicit order $k_0(A)$ in Theorem~\ref{riesz} grows
exponentially with $A$. For a growing radius, the rate in that
exponential determines which lower shells contribute to the bound
in \eqref{finite}. We now improve this rate by controlling derivatives
of the characteristic function at a frequency where exponentials
associated with distinct points are orthogonal.

We keep the same Riesz mean $\cR_k$, writing $S=L+u$ and using
$B$ for its cutoff and $x$ for the squared radius of the ball
being counted. The random variables and their normalizations
are local to this argument.

\begin{theorem}\label{power}
For all sufficiently large integers $k$, every translate $S$
of a weakly stable lattice of rank $n\ge1$ and every
$0\le B\le0.9102\log k$,
\[
 \cR_k(S,B)\le \cR_k(\Z^n,B).
\]
\end{theorem}
\begin{corollary}\label{growth-count}
Uniformly over $1\le x\le0.91\log\log n$ and all translates $S=L+u$ of weakly stable lattices, as $n\to\infty$,
\begin{equation}\label{first}
 N_S(\sqrt x)\le(1+o(1))(2en/x)^x.
\end{equation}
At integer values $j$ in this range,
\begin{equation}\label{second}
 N_S(\sqrt j)\le(1+o(1))2^j\binom nj .
\end{equation}
In particular the latter bound is attained asymptotically by $\Z^n$.
More generally, for squared radii $x$ in this range whose distance
to the next strictly larger integer is at least a fixed $\epsilon>0$,
\[
 N_S(\sqrt x)\le n^{\lfloor x\rfloor+o(1)} .
\]
\end{corollary}
\begin{proof}
Choose $k=\lfloor(\log n)^{0.9999}\rfloor$. Then uniformly in
the range considered, $x+1\le0.9102\log k$ for all sufficiently large
$n$, since $0.9102\cdot0.9999>0.91$. For $s=\log(2n/x)$
put $B=x+k/s$. Concavity of $\log(B-y)$ gives
\[
 N_S(\sqrt x)\le\frac{\cR_k(\Z^n,B)}{(B-x)^k}
 \le e^{sx}\left(\sum_{m\in\Z}e^{-sm^2}\right)^n
 \le e^{sx}\exp\left(x+O(x^4/n^3)\right),
\]
using $2n e^{-s}=x$.

For $j=\lfloor x\rfloor$ take $B=j+1$. Write $a_i=a_i(n)$ for the
shell count from Section~\ref{counts}. We have
$a_i\le 2^i\binom{n+i-1}{i}$ by counting weak compositions of $i$
and assigning signs to nonzero terms. Thus
\[
 (j+1-x)^k N_S(\sqrt x)
 \le\sum_{i=0}^j a_i(j+1-i)^k
 \le(1+o(1))2^j\binom nj .
\]
Indeed the ratio of successive composition bounds going down one level
is at most $j/(2n)$, and $(1+h)^k\le2^{hk}$ for integer $h\ge0$.
Here $j2^k/n=o(1)$ and
$\binom{n+j-1}{j}/\binom nj=1+O(j^2/n)$.
When $x=j$ there is no prefactor and one obtains \eqref{second},
while for $j+1-x\ge\epsilon$ the inverse prefactor is $n^{o(1)}$.
\qed\end{proof}

\subsection{Reduction to an interior maximum}\label{g-reduction}
We prove Theorem~\ref{power} by contradiction.
For a weakly stable lattice $L$ of rank $d$ and $t/\log(2d)\to\infty$
we use the bound
\begin{equation}
 \sum_{v\in L+u}e^{-t\norm v^2}
 \le \left(1-\exp(-t/(2\pi e))\right)^{-d}=1+o(1).
\end{equation}
This is the spectral comparison of Letwin, Reis and Rothvoss
\cite[Section 4.4]{LRR}, with Poisson summation to handle
translates. We use this estimate only in Section~\ref{small}.

The splitting argument in Section~\ref{reduce} applies with $k$
fixed throughout the entire interval $0\le B\le 0.9102\log k$.
At each step choose a section of minimum root determinant
and pass to its orthogonal quotient. We will also use this
filtration in Section~\ref{region}.
Each section becomes stable after division by its root determinant.
The root determinants are nondecreasing by multiplicativity of
covolumes when lifting sublattices.

Suppose Theorem~\ref{power} fails along a sequence $k\to\infty$.
Take the smallest failing rank $d$ at each $k$ over the whole interval
of parameters, then a failing value $B$ and a maximum at that $B$
over stable lattices of rank $d$ and all their translates.
The maximum exists by compactness of the stable locus and of the
translation torus. By the reductions it strictly exceeds
$\cR_k(\Z^d,B)$ and the maximizing lattice has no proper nonzero
section of determinant one. Hence all sufficiently small
determinant-preserving deformations are admissible, by discreteness
of the exterior powers. Write $S$ for the maximizing translate.

\subsection{Small ranks relative to the power}\label{small}
We first exclude $d\le k^4$. Put $T=k/B$, so that
$T\ge k/(0.9102\log k)$ and $\log d=o(T)$. Let $u$ be a
shortest point of $S$. We have
\[
 1< B^{-k} \cR_k(S,B)
 \le e^{-T\norm u^2/2}\sum_{v\in S}e^{-T\norm v^2/2}
 \le e^{-T\norm u^2/2}(1+o(1)).
\]
Thus $\norm u^2=o(1/T)$. The function
$y\mapsto B^{-k}\cR_k(L+y,B)$ is strictly concave along the segment
from zero to $u$. Indeed the term at the origin has Hessian
$-2T(1+o(1))I+O(T^2\norm u^2)$ in operator norm there.
For $v\in L\setminus\{0\}$, $\norm{v+y}^2\ge1/2$ on the segment.
The norm of the Hessian of its contribution is bounded by
\[
 (2T+4T^2\norm{v+y}^2)e^{-(1-2/k)T\norm{v+y}^2}.
\]
Summing by the mass estimate at $T/4$ gives $o(T)$.
Evenness now forces $u=0$. Rank one and $B\le1$ are immediate.

Assume $d\ge2$ and $B>1$. Give nonzero $v\in L$ weights
$(B-\norm v^2)_+^{k-1}$, normalized to a probability law.
The denominator is at least $2d(B-1)^{k-1}$ since the nonzero
power sum exceeds $2d(B-1)^k$ and $\norm v\ge1$.
The mean squared length $m$ under this law tends to one.
Indeed for each fixed $\epsilon\in(0,1)$ the contribution
from $r=\norm v^2\ge1+\epsilon$ is at most
\[
 \frac B{2d}\sum_{r\ge1+\epsilon}
       \exp\big(-(k-1)(r-1)/(B-1)\big)=o(1).
\]
Here the sum runs over the vectors and the estimate follows by
reserving half of $r-1$ for exponential decay and using
$r-1\ge\epsilon r/(1+\epsilon)$ for the rest.

For a symmetric trace-free matrix $H$, deform all points by
$\exp(sH/2)$. The first two variations at $s=0$ imply
\begin{equation}\label{var}
 \E XX^\top=(m/d)I,\qquad
 \E(X^\top H X)^2\le \frac{Bm}{(k-1)d}\tr(H^2).
\end{equation}
Here $X$ is the random point. More precisely, the mean of $(X^\top H X)^2/(B-\norm X^2)$ is bounded by $\E X^\top H^2 X/(k-1)$ by the second derivative test.
For an orthogonal projection $P$ of rank $j\ge \lceil d/2\rceil$
use $H=P-(j/d)I$. Since $\norm X^2\ge1$, the probability of
$PX=0$ is at most $O(B/k)$ by \eqref{var}, uniformly in $j$.
Starting with $j=d$ and proceeding down to $\lceil d/2\rceil$,
take $P$ to project onto the complement of the points chosen
earlier. At each step choose a point with positive squared
projection length at most $m(j/d)/(1-O(B/k))$ by averaging.
At least one third of these ranks have $j/d\le 3/4$ for every
$d\ge2$. The product of the selected squared projection lengths
is then less than one for large $k$, contradicting weak stability.
\subsection{A convex fundamental region and its Stein kernel}\label{region}
We now work with $d>k^4$. For stable lattices of rank $d$,
Laarhoven~\cite[Theorem~1]{SW} proves the Shapira--Weiss covering
radius bound $\mu(\Lambda)\le\sqrt d/2$ in every dimension.
Our lift uses the Voronoi moment estimate from the same paper
\cite[Theorem~15 and p.~22]{SW}. For any such lattice $\Lambda$,
the mean squared distance $M(\Lambda)$ from a Haar class to zero
is at most $c_0 d$, where $c_0=1.02386798/12$. The same result
applies to the dual lattice, which is stable by the determinant
identity between primitive sections and dual orthogonal quotients.

For a positive definite matrix $A$ we first show
\begin{equation}\label{metric}
 M(A^{1/2}\Lambda)\le c_0\tr A .
\end{equation}
Use the minimum-section filtration of Section~\ref{g-reduction}, this time for
$A^{1/2}\Lambda$. Denote the root determinants by
$\lambda_1\le\cdots\le\lambda_d$, each repeated with multiplicity
equal to the rank of the corresponding factor.
The squared distance costs of successive rounding add, starting
in the final quotient. Conditional on the quotient class, the
remaining class in the kernel is uniform. Thus the left side of
\eqref{metric} is at most $c_0\sum\lambda_i^2$.
At a factor boundary the product of the last $j$ scales is the
covolume of the corresponding orthogonal quotient. Before applying
$A^{1/2}$ that quotient has covolume at most one by stability of
$\Lambda$. The induced map between quotients expands $j$-volume
by at most the product of the $j$ largest singular values of $A^{1/2}$. To see this, apply the map to a basis of the source orthogonal complement and
then project. Between boundaries the sum of the last $j$ log scales
is linear in $j$, while the sum of the $j$ largest log singular values
is concave. Total sums agree by determinants. Majorization applied to
$\exp(2x)$ gives $\sum\lambda_i^2\le\tr A$.

Set $\Lambda=L^*$. Maximize $M(A^{1/2}\Lambda)+d^{-2}\log\det A$
subject to $A\succ0$ and $\tr A=1$. The maximum exists by
\eqref{metric} and the boundary penalty. In each class choose its
representative $y$ minimizing $y^\top A y$. These representatives of
uniform classes form a random vector $Y$ uniform on a centrally
symmetric convex fundamental region.
The derivative of the first term in direction $D$ is $\E Y^\top D Y$.
Indeed, on a fixed bounded fundamental region only finitely many representatives compete
locally in $A$, and ties are null. Thus
\[
 \Cov(Y)+d^{-2}A^{-1}=\eta I,\qquad
 \eta=M(A^{1/2}\Lambda)+1/d\le c_0+1/d .
\]
The formula for $\eta$ follows by multiplying by $A$ and taking
traces. Write $b=d^{-1}\E\norm Y^2$. By the Gaussian entropy bound
and volume one, $b\ge 1/(2\pi e)$. For large $d$ we have
$\Cov(Y)\preceq0.08533 I$. In particular
\begin{equation}\label{lambda}
 \sqrt{2\pi/e}\le\lambda=2\pi\sqrt b<1.8355 .
\end{equation}

The Poincar\'e inequality of Bizeul, Klartag and Lehec
\cite{KLS} applied in isotropic coordinates gives
$\Var h(Y)\le C\E\norm{\nabla h(Y)}^2$ with absolute $C$.
The functional $\nabla h\mapsto \E Y_i h(Y)$ on the closed span
of gradients in $L^2$ has norm at most $(C\E Y_i^2)^{1/2}$
by centering and Cauchy--Schwarz. Stacking its Riesz representatives
as rows gives a matrix $\tau=\tau(Y)$ with
\begin{equation}\label{growth-stein}
 \E[Y h(Y)]=\E[\tau(Y)\nabla h(Y)],\quad
 \E\norm{\tau}_{\HS}^2=O(d),\quad \Var(\norm Y^2)=O(d).
\end{equation}
The last estimate follows from Poincar\'e applied to $\norm Y^2$.
We use this kernel to compare characteristic functions with Gaussians,
as in Section~\ref{fixed} and the inner-product approach of \cite{Liu}. The argument below concerns discrete
frequencies in an arbitrary translate and interpolates the error
in the differential equation.

\subsection{Selecting a direction at a maximum}
From now on $X$ is sampled from \emph{all} points $v\in S$
with weights $(B-\norm v^2)_+^{k-1}$. A zero point, when present,
does not change the variation identities except for normalization.
Write $m=\E\norm X^2>0$. Since the translation is allowed to vary
along with the lattice, the same computation gives \eqref{var}.
We take $Y$ independent of $X$.
For $v\in S$ put $r_v=\norm v^2$ and
\[
 W_v=\langle v,Y\rangle/\sqrt b,\qquad
 \phi_v(z)=\E\exp(\ii zW_v),\qquad \gamma=0.549 .
\]

\begin{lemma}\label{direction}
Along the sequence of putative counterexamples one may choose
$v\in S$ with $r=r_v\to\infty$ and $r\le0.9102\log k$ such that
$W=W_v$ satisfies, for smooth tests with bounded derivatives,
\begin{equation}\label{scalar}
 \left|\E[Wh(W)]-r\E h'(W)\right|
 \le e^{-\gamma r}\norm{h'(W)}_{L^2}
   +O(rd^{-3/8})\left(\norm{h'}_\infty+\norm{h''}_\infty\right).
\end{equation}
At the frequency $\lambda$ of \eqref{lambda}, we have
\begin{equation}\label{jets}
 |\phi_v^{(j)}(\lambda)|\le d^{-0.00001r}
              \qquad(0\le j\le0.9999r,\ j\text{ integral}).
\end{equation}
\end{lemma}
\begin{proof}
For $v\ne0$ put
$\nu(v)=r_v\Pr[X=v]/m$. Under this law
$\E_\nu[vv^\top/r_v]=I/d$ and every atom is at most $1/d$.
By \eqref{var}, applied to the trace-free symmetric part of $\tau$,
\begin{align*}
 \E_\nu\E_Y\left|v^\top\tau v-\frac{r_v}d\tr\tau\right|^2
       &\le \frac{B^2}{(k-1)d}\E\norm{\tau}_{\HS}^2=O(B^2/k),\\
 \E_\nu\E_Y\norm{\tau v}^2
       &\le \frac B d\E\norm{\tau}_{\HS}^2=O(B).
\end{align*}
Since $2\gamma\cdot0.9102<1$, except on a set of $\nu$-probability
$o(1)$ we have
\[
 \left\|v^\top\tau v-\tfrac{r_v}d\tr\tau\right\|_{L^2}
       \le b\min(k^{-1/4},e^{-\gamma r_v}),\qquad
 \E_Y\norm{\tau v}^2\le d^{1/4}.
\]
Applying \eqref{growth-stein} to $h(W)$ gives
$\E Wh(W)=b^{-1}\E v^\top\tau v h'(W)$. The same identity with
$Y_i h'(W)$ in row $i$, summed over $i$, gives
\[
 \E[(\tr\tau) h'(W)]
   =\E[\norm Y^2 h'(W)]-b^{-1/2}\E[Y^\top\tau v h''(W)] .
\]
Cauchy--Schwarz and \eqref{growth-stein} now yield \eqref{scalar}, also
with $k^{-1/4}$ in place of $e^{-\gamma r}$.

The exponentials $\exp(\ii\lambda W_v)$ for $v\in S$ are orthonormal,
since differences of distinct points lie in $L\setminus\{0\}$.
Bessel's inequality gives $\E_\nu|\phi_v(\lambda)|^2\le1/d$.
We may therefore require $|\phi_v(\lambda)|\le d^{-1/4}$ at cost
$o(1)$ in probability. On the remaining set $r_v\to\infty$ uniformly.
Otherwise applying \eqref{scalar} with error $k^{-1/4}$ to
$h(w)=\exp(\ii s w)$ for $0\le s\le\lambda$ and integrating
$\phi_v'(s)+r_v s\phi_v(s)=o(1)$ would give
$\phi_v(\lambda)=\exp(-r_v\lambda^2/2)+o(1)$ along a bounded
subsequence, a contradiction.

We exploit the size of the extremal power sum to obtain many more
derivative estimates. At most one point of $S$ has $r_v<1/4$, since
points are separated by at least one. Hence
\[
 \sum_{v\in S}r_v(B-r_v)_+^{k-1}
 \ge \frac{\cR_k(S,B)-B^k}{4B}
 \ge \frac{2^j\binom dj}{4B}(B-j)^k
 \qquad(1\le j<B,\ j\le d).
\]
Use the shell of integer vectors with $j$ entries equal to $\pm1$.
For $\ell\le r_v<\ell+1$ with $\ell\to\infty$, take $j=\ell-1$,
so $B-j\ge1$ on the support. We obtain
\[
 \nu(v)\le\frac{4B^2}{2^j\binom dj}\le d^{-(1-o(1))\ell}.
\]
Here $B=O(\log k)=O(\log d)$, so all error estimates are uniform.

For each derivative order $a\ge1$, apply Bessel to the entries
of $Y^{\otimes a}$ and use Cauchy--Schwarz to get
\[
 \sum_{\ell\le r_v<\ell+1}|\phi_v^{(a)}(\lambda)|^2
 \le ((\ell+1)/b)^a\E\norm Y^{2a}
 \le (C(\ell+1)a^2d)^a .
\]
The bound at $a=0$ is one. The moment estimate follows by
Minkowski's inequality for $\sum Y_i^2$ in $L^a$ and the
exponential tails of the one-dimensional marginals. Indeed each
survival function is log-concave by Pr\'ekopa's theorem, and
Chebyshev at twice the standard deviation gives a uniform
exponential tail by symmetry and log-concavity.
Consequently at most $d^{(0.9999+0.00002+o(1))(\ell+1)}$ points
fail \eqref{jets} at any given order.
The preceding atom bound and $\ell\to\infty$ show that the
exceptions have total probability $o(1)$, even after summing
over the $O((1+\log d)^2)$ choices of shell and order.
\qed\end{proof}

\subsection{An exponential moment estimate}
For the selected direction and uniformly for $0\le a\le1.4818$,
\begin{equation}\label{mgf}
 \E\exp(a|W|)\le \exp\left((a^2/2+o(1))r\right).
\end{equation}
To see this take an independent standard Gaussian $G$ and let
$D=W+G$, $T(u)=\Pr[D\ge u]$ and $p=-T'$. The survival function
$T$ is log-concave and $T(0)=1/2$. For $u\ge0$,
\[
 uT(u)\le\E[D{\bf1}_{D\ge u}]\le(u+O(\sqrt r))T(u).
\]
Indeed $T(u+y)/T(u)\le T(y)/T(0)$ for $y\ge0$ and
$\E D^2=O(r)$. Use $h_u(w)=\Pr(G\ge u-w)$ in \eqref{scalar}.
Its first two derivatives are uniformly bounded, and
\[
 \E h_u'(W)=p(u)=\E[G{\bf1}_{D\ge u}],\qquad
 \norm{h_u'(W)}_{L^2}\le\sqrt{T(u)}.
\]
The latter inequality follows from conditional Cauchy--Schwarz
applied to $G{\bf1}_{D\ge u}$. Thus for $T(u)\ge e^{-1.0979r}$,
\[
 (r+1)p(u)/T(u)=u+O(\sqrt r).
\]
Here $1.0979<2\gamma$ and $r d^{-3/8}\exp(1.0979r)=o(1)$
since $d>k^4$ and $r\le0.9102\log k$.
Let $u_*$ satisfy $T(u_*)=e^{-1.0979r}$. Integration up to this
point yields
\[
 -\log T(u)=\frac{u^2}{2(r+1)}+O(1+u/\sqrt r)
 \qquad(0\le u\le u_*).
\]
Evaluating at $u_*$ gives $u_*/r=\sqrt{2\cdot1.0979}+o(1)$.
In particular $p(u_*)/T(u_*)=\sqrt{2\cdot1.0979}+o(1)$ exceeds
$1.4818$ by a fixed positive margin. Beyond $u_*$ the exponential
tangent bounds $T$ from above by log-concavity.
Integrating $e^{au}T(u)$, completing the square up to $u_*$
and using this tangent beyond it, gives
$\E e^{a|D|}\le \exp((a^2/2+o(1))r)$.
Conditional Jensen gives \eqref{mgf}.
\section{A disk estimate for the Stein remainder}\label{quintic-disk}

We show that the directions in Lemma~\ref{direction} cannot exist
along the stated sequence. Write
\[
 \rho=0.7409,\; \eta=0.9998,\;
 V(y)=y^2-(|y|-\rho)_+^2,\;
 D(z)=\phi_v'(z)+rz\phi_v(z).
\]
Here $r\to\infty$, $r\le(0.9102/4)\log d$, and
$0.5485<\rho^2<0.549$. We shall use the following estimate uniformly on bounded subsets of the indicated strip.
\begin{equation}\label{rc:steingrowth}
  |D(z)|\le \exp\big(r[-\rho^2+V(\operatorname{Im}z)+o(1)]\big),
  \qquad |\operatorname{Im}z|\le 1.478 .
\end{equation}
The linear part of $V$ comes from truncating the Stein test before
applying Cauchy--Schwarz.

\paragraph{The truncation.}
Put $y=|\operatorname{Im}z|$. To apply \eqref{scalar} with bounded derivatives we use a cutoff. Let $\chi$ be a smooth function between
zero and one, equal to one for $|w|\le 2\rho r$ and zero for
$|w|\ge 2\rho r+1$, with the first two derivatives uniformly bounded.
Take $h(w)=\chi(w)e^{izw}$. The term containing $rd^{-3/8}$ in \eqref{scalar} is at most
$\exp(r[2\rho y-1.64+o(1)])$, since the derivative suprema are
at most $\exp(2\rho yr+O(1))$ and $r\le(0.9102/4)\log d$. This
is negligible on the scale of \eqref{rc:steingrowth}, since
$2\rho y-\rho^2\le V(y)$ and $2\rho^2<1.64$.
By \eqref{mgf}, for $y\le\rho$ we have
$\norm{h'(W)}_{L^2}\le\exp(r[y^2+o(1)])$.
For $y>\rho$ use
\[
 \mathbb E\big[e^{2y|W|}{\bf1}_{|W|\le 2\rho r+1}\big]
 \le e^{2(y-\rho)(2\rho r+1)}\,\mathbb E e^{2\rho|W|}
 \le\exp(r[4\rho y-2\rho^2+o(1)]).
\]
Thus $\norm{h'(W)}_{L^2}\le\exp(r[V(y)+o(1)])$ in both cases.
The cost of removing $\chi$, including the derivative term, is
bounded by a constant times
\[
 \mathbb E\big[(r+|W|)e^{y|W|}{\bf1}_{|W|\ge 2\rho r}\big]
 \le\exp(r[2\rho y-2\rho^2+o(1)]).
\]
Indeed $(r+x)e^{-(2\rho-y)x}$ decreases for $x\ge 2\rho r$ for
large $r$, uniformly since $2\rho-y\ge0.0038$, and we use \eqref{mgf}
at $2\rho$. Since $2\rho y-2\rho^2\le V(y)-\rho^2$,
we obtain \eqref{rc:steingrowth}.

\paragraph{The analytic comparison.}
Write
\[
 P(w)=1.175w-0.221w^3+0.082w^5,\qquad
 f(w)=\lambda-P(w).
\]
For $|w|\le1$ the imaginary part of $f(w)$ is bounded in absolute
value by $1.478$. The function $D(f(w))$ is analytic, by the
exponential moment bound. Let $\mathcal V$ be the Poisson extension
to the unit disk of $V(\operatorname{Im}P(e^{i\theta}))$.
We claim that uniformly for $d^{-0.000001}\le |w|\le1$,
\begin{equation}\label{rc:ann}
 \frac1r\log |D(f(w))|\le
 -\rho^2+\mathcal V(w)+\eta\log|w|+o(1).
\end{equation}
The outer boundary estimate follows from \eqref{rc:steingrowth}.
For the inner boundary, put $\epsilon=d^{-0.000001}$ and
$J=\lceil 0.99985r\rceil$. For large $r$ the derivatives of $D$ at
$\lambda$ through order $J-1$ have absolute values at most
$d^{-0.000009r}$ by \eqref{jets}, since only factors polynomial in
$r$ are lost. For $|w|\le\epsilon$ the corresponding Taylor sum
is at most $2d^{-0.000009r}$. On $|z-\lambda|=1$ the bound
\eqref{rc:steingrowth} is $\exp(O(r))$.
Cauchy's estimate therefore bounds the remainder by
$\exp(O(r))(2\epsilon)^J$. Both bounds are at most
$\epsilon^{\eta r}\exp(-\omega(r))$. This proves the inner boundary
estimate and the subharmonic maximum principle gives \eqref{rc:ann}.

We will verify the scalar inequality below for $L=1.8355$.
\begin{equation}\label{rc:scalar}
 \frac{(L-P(u))^2}2+\mathcal V(u)+\eta\log u <0.5485
 \qquad(0<u\le1).
\end{equation}
Here $\sqrt{2\pi/e}\le\lambda\le L$,
$P'(u)>0$ for $0\le u\le1$, and $P(1)=1.036$.
Hence $0<f(1)\le L-P(1)$ and $(L-P(1))^2/2<\rho^2$.
On $0\le s\le f(1)$ equation \eqref{rc:steingrowth} gives
$e^{rs^2/2}|D(s)|=o(1)$ uniformly. On $f(1)\le s\le\lambda$
use $s=f(u)$, inequality \eqref{rc:ann} and \eqref{rc:scalar} for
$u\ge\epsilon$, and the Taylor bound just proved otherwise. This
gives the same uniform $o(1)$ estimate. Integration now yields
\[
 e^{r\lambda^2/2}\phi_v(\lambda)-1
    =\int_0^\lambda e^{rs^2/2}D(s)\,ds=o(1).
\]
This contradicts \eqref{jets} at order zero.

\paragraph{Certifying the Poisson estimate.}
Write $P(w)=\sum_{j=1,3,5}a_j w^j$. The Poisson extension of
$(\operatorname{Im}P(e^{i\theta}))^2$ at $u$ equals
$\tfrac12\sum_{j,k}a_j a_k(u^{|j-k|}-u^{j+k})$.
Thus adding $(L-P(u))^2/2$ gives the polynomial
\[
 Q(u)=L^2/2-LP(u)+\tfrac12\sum_{j,k}a_j a_k u^{|j-k|}.
\]
It remains to subtract a lower bound for the Poisson extension of
$(|\operatorname{Im}P|-\rho)_+^2$.
On the unit circle $|\operatorname{Im}P|=g(|\sin\theta|)$ where
\[
 g(s)=0.922s-0.756s^3+1.312s^5 .
\]
This is increasing on $[0,1]$ since the derivative is quadratic
in $s^2$ with negative discriminant and positive leading coefficient.
For $1\le i\le160$ let $x_i=i/160$ and $t_i$ be $(1+x_i^2)^{-1/2}$
rounded down to a multiple of $10^{-12}$. Put
$G_i=(g(t_i)-\rho)_+^2$ and $G_{161}=0$.
A lower step approximation is
\[
 (|\operatorname{Im}P|-\rho)_+^2
 \ge\sum_{i=1}^{160}(G_i-G_{i+1}){\bf1}_{|\cot\theta|\le x_i}.
\]
The Poisson mass at real $u$ of each indicated pair of arcs is
\[
 \frac2\pi\arctan\left(x_i\,\frac{1-u^2}{1+u^2}\right).
\]
This follows by doubling the angle, which sends the Poisson measure
at $u$ to that at $u^2$, and integrating over the single resulting
arc centred at $-1$.

For a reproducible rational certificate define $q=(1-u^2)/(1+u^2)$
and $v=(1-u)/(1+u)$. Replace $\arctan(x_i q)$ by its lower Taylor
sum through degree 15, $2/\pi$ by $2/3.141593$, and
$-\log u$ by the lower bound $2\sum_{j=1,3,\ldots,9}v^j/j$.
The resulting sufficient condition for \eqref{rc:scalar} is
\[
 \begin{split}
 0<&\;0.5485-Q(u)+2\eta\sum_{j=1,3,\ldots,9}\frac{v^j}{j}\\
 &+\frac{2}{3.141593}
 \sum_{i=1}^{160}(G_i-G_{i+1})
 \sum_{j=1,3,\ldots,15}(-1)^{(j-1)/2}\frac{(x_i q)^j}{j}.
 \end{split}
\]
Multiplication by $(1+u)^9(1+u^2)^{15}$ gives a polynomial of degree
at most 44. Its degree-44 Bernstein coefficients are strictly
positive on both $[0,1/2]$ and $[1/2,1]$, as checked by
\texttt{check\_growth.py} using only rational arithmetic. The same
file verifies the constants in the preceding moment and remainder
estimates. This completes the proof of Theorem~\ref{power}.\qed

\section{Counting points in and near the unit ball}
\label{sec:transition}

We return to the fixed-radius problem. Theorem~\ref{count}
gives a bound independent of $n$ at each fixed $B<1$ and a
linear bound at $B=1$. The argument below quantifies the transition
by separating points that pair about a common midpoint from
those that remain unpaired.

\subsection{A bound in terms of the affine dimension}
Let $B_2^n$ be the closed unit ball. In the rest of the paper write
$S=(L+u)\cap\sqrt B\,B_2^n$ for $0\le B\le1$.
Define
\[
 b_j=\frac{j}{(j+1)^{1+1/j}}\quad(j\ge1),\qquad
 D=\max\big(\{0\}\cup\{1\le j\le n:b_j\le B\}\big).
\]
For $0<B<1$ put $P(B)=2\log 2/\log(1/B)$, with $P(0)=0$ and
$P(1)=+\infty$.

\begin{theorem}\label{thm:transition}
With absolute implied constants,
\[
 D+1\le M_n(B)\le D+1+\min(D,P(B))+O(\log(D+2)).
\]
In particular, if $B\uparrow1$ and
$\liminf\; n(1-B)/\log(1/(1-B))\ge1$, then
\[
 M_n(B)\sim \frac{\log(1/(1-B))}{1-B}.
\]
For the centred ball at $B=1$ the maximum is exactly $2n+1$.
\end{theorem}

We first prove a linear algebra fact. The Gram loss of an independent
column family is $\sum_i(\lambda_i-1-\log\lambda_i)$ for the eigenvalues
of its Gram matrix. All norms of matrices with subscript $F$ are
Frobenius norms.

\begin{lemma}\label{lem:xb-frame}
Let $\mathcal V$ be a finite family of vectors of rank $r$.
Suppose every independent subfamily has Gram loss at most $D_0\ge1$,
and distinct vectors $x,y$ satisfy
$\min(\norm{x-y},\norm{x+y})\ge1/2$.
After removal of some basis the remaining vectors have rank $O(D_0)$,
with an absolute constant.
\end{lemma}
\begin{proof}
Work in the span. Take a basis matrix $A$ and let $E$ be any independent
family of $h$ remaining columns. Every independent matrix $T$ of columns
is within squared Frobenius distance $D_0$ of an orthonormal frame,
by polar decomposition and
$(\sqrt{\lambda}-1)^2\le\lambda-1-\log\lambda$.
Let $U,V$ be such frames for $A,E$ and put $H=U^\top V$.
Thus $H$ has orthonormal columns.

For arbitrary subfamilies $I,J$ consider $H'=U_I^\top V_J$.
Put $p=|I|+|J|-\operatorname{rank}[A_I,E_J]$.
We claim that for the singular values $\sigma_i$ of $H'$,
\[
  \sum_i\sigma_i^2\le p+32D_0,\qquad
  \sum_i\sigma_i^4\ge p-8D_0 .
\]
Indeed, delete $p$ columns leaving an independent subfamily of
$[A_I,E_J]$. The corresponding submatrix of $[U_I,V_J]$ is within
Frobenius distance $(1+\sqrt2)\sqrt{D_0}$ of an orthonormal frame,
and has operator norm at most $\sqrt2$. Its Gram matrix therefore
differs from the identity by at most $(1+\sqrt2)^2\sqrt{D_0}$ in
Frobenius norm. The off-diagonal block occurs twice, so its squared Frobenius norm is at most $(1+\sqrt2)^4 D_0/2<32D_0$. Each deleted column restores at most one to
$\norm{H'}_F^2$, proving the first inequality.
For the second, the sum of the $p$ smallest eigenvalues of the Gram
matrix of $[U_I,V_J]$ is at most $2D_0$, by testing on the kernel of
$[A_I,E_J]$. These eigenvalues are $1-\sigma_i$ for the $p$ largest
singular values of $H'$, by the block Gram formula, since
$p\le\min(|I|,|J|)$. Use $1-\sigma_i^4\le4(1-\sigma_i)$.

Retain each row and column of $H$ independently with probability $1/2$.
Writing $a_i=\sum_j H_{ij}^2\le1$, expansion of
$\operatorname{tr}((H'^\top H')^2)$ gives
\[
 16\E\sum_i\sigma_i^4
   =2h+\sum_i a_i^2+\sum_{ij}H_{ij}^4.
\]
Indeed the four terms in the expansion of the sampling probability
$ (1+{\bf1}_{i=i'})(1+{\bf1}_{j=j'})/16$
give respectively $h,\sum_i a_i^2,h,\sum_{ij}H_{ij}^4$.
Since $\E\sum_i\sigma_i^2=h/4$, we obtain
\[
 h-\sum_{ij}H_{ij}^4\le 16\cdot40D_0.
\]
At most $200D_0$ columns in the two original families together
moved by more than $1/10$ in the orthonormal approximation.
For all other pairs $|H_{ij}|\le0.98$, by the separation assumption.
The exceptional rows and columns contribute at most $200D_0$
to the sum of fourth powers, so $h\le 0.98^2 h+O(D_0)$, as required.
\qed\end{proof}

\begin{proof}[Theorem~\ref{thm:transition}]
Suppose $S$ is nonempty and has affine dimension $d$. Project the
origin onto its affine span and use this point as the origin therein.
All norms are still at most $\sqrt B$. The differences lie in a
weakly stable lattice in this span after translation to a linear space.
For any $d+1$ affinely independent points, the volume spanned by the
$d$ differences from the first point is at least one.
On centering the rows at their mean and appending a column of ones,
the squared determinant is at most
$(d+1)((d+1)B/d)^d$ by the arithmetic--geometric mean inequality
when $d>0$. Thus $d\le D$.

For the converse, in the sum-zero hyperplane of $\R^{j+1}$ put
$J_j=(j+1)^{-1/(2j)}A_j$, where $A_j$ is the integer lattice
in this hyperplane. This is stable. Indeed any matrix of $l$ independent
columns in $A_j$ has at least $l+1$ nonzero maximal minors.
Fix $l$ independent rows. For each of them there is a row outside
this basis that can replace it, because all rows sum to zero.
Cauchy--Binet and $(l+1)^{1/l}\ge(j+1)^{1/j}$ give weak stability
after scaling, and the basis $e_i-e_{j+1}$ gives determinant one.
The scaled projections of the $j+1$ coordinate vectors lie in a
single translate of $J_j$ and have squared norm $b_j$.
Take $j=D$ and append orthogonal integer directions when necessary.
This proves the lower bound, with $D=0$ immediate.

\paragraph{Counting the unpaired points.}
For $d\ge1$ put $r=d+1$ and append the coordinate $1/\sqrt r$ to
each point, obtaining a family of rank $r$. Every basis has squared
determinant at least $1/r$ and squared column norms at most $1+1/r$.
For any independent subfamily extend it to a basis. Hadamard's
inequality on the added columns gives squared volume at least
$1/(\mathrm e r)$ for the subfamily. Thus every independent
subfamily has Gram loss at most $2+\log r$.

Call two distinct points paired if $\norm{x+y}<1/2$, using the
projected coordinates. These pairs form a matching because distinct sums, which
differ by lattice vectors, cannot both have norm below $1/2$.
Write $p$ for the number of pairs. Keep a single member of every such pair and retain all unpaired points. Lemma~\ref{lem:xb-frame} applies because differences have norm at least one and all remaining sums have norm at least $1/2$. After removing a basis the remaining points have augmented rank $O(\log r)$.
A subset of augmented rank $q$ lies in an affine flat of dimension
at most $q-1$. Its size is $O(q)$ by Theorem~\ref{count} at squared
radius one, applied after projection of the centre onto the flat
and restriction to the difference lattice.
Consequently
\[
 |S|-p\le d+1+O(\log(d+2)).
\]
In particular $p\le d+1+O(\log(d+2))$.

\paragraph{Counting the pairs.}
If $p>0$, write the pairs as $a\pm y_i$ with the common midpoint
$a$. The vectors $y_i$ have squared norm at most $B-\norm a^2$.
Also $2y_i$ and $y_i-y_j$ are lattice vectors. For any independent
$l$ of the $y_i$, doubling the first and subtracting its original value from
the others gives lattice vectors of volume at least one.
Thus their original squared volume is at least $1/4$.
It follows that their rank $l$ satisfies
$(B-\norm a^2)^l\ge1/4$, and every independent subfamily
has Gram loss at most $\log 4$.
All the sums and differences of distinct representatives have
norm at least one. Lemma~\ref{lem:xb-frame} and the same restriction
argument at squared radius one yield $p\le l+O(1)$.
Hence $p\le P(B)+O(1)$, proving the asserted upper bound.
Since $1-b_j\sim(\log j)/j$, its asymptotic consequence follows
by inversion and $P(B)=O(1/(1-B))$.

For the centred ball at $B=1$ all nonzero points are unit vectors,
and two independent such vectors are orthogonal by the area bound.
\qed\end{proof}

\begin{lemma}\label{antipodal}
Suppose $S=(L+u_0)\cap B_2^n$ has at least $2n+8$ points and $n$
is sufficiently large. Then $S$ contains $n-O(\log n)$ disjoint
pairs $u\pm y_i$ having the same sum $2u$, with
$\norm u=O(n^{-1/2})$. The representatives $y_i$ may be taken
linearly independent.
\end{lemma}
\begin{proof}
Use the preceding proof at $B=1$. The upper bound on $|S|$ gives
$d=n-O(\log n)$, and the bound on $|S|-p$ gives $p\ge n-O(\log n)$.
Hence the rank $l$ of the paired representatives is at least
$n-O(\log n)$. Returning to the original coordinates preserves
the common midpoint property. From $\norm{u\pm y_i}\le1$ we get
$\norm{y_i}^2\le1-\norm u^2$. The doubling argument gives
$(1-\norm u^2)^l\ge1/4$, so $\norm u^2\le(\log4)/l$.
\qed\end{proof}
\subsection{The exact endpoint for large dimensions}

We use a counting lemma for binary matrices. A basis of a matrix
of rank $s$ means a set of $s$ independent columns, distinguished
by their positions.

\begin{lemma}\label{lem:xb-binary}
Let a binary rank-five matrix with $m$ nonzero columns have the
same independent sets of columns as some real matrix. Suppose
every nonzero word of the binary row space has even weight at least
four. Then the matrix has at least $16m$ bases.
\end{lemma}
\begin{proof}
Contract a column by quotienting by its span and delete all resulting
zeros. Real representability persists, and the new binary words
are restrictions of old words vanishing on the contracted column
and all of its copies. Thus the weight condition persists as well.
Write $b$ for the number of bases of a rank-$s$ matrix.
Counting a basis with a marked element gives
$sb=\sum_e b_e$, with $b_e$ the basis count after contracting $e$.

In rank one we have at least four columns. In rank two the multiplicities
of the three nonzero types have pair sums at least four, hence at
least six columns and at least twelve bases. With seven columns
the multiplicities must be $1,3,3$ by evenness, giving fifteen bases.
In rank three at least eight columns are needed. Indeed seven would
force seven different types, since contracting any type must leave
at least six. The seven nonzero binary triples do not admit a real
representation. To see this, take a basis $a,b,c$, using rescaling
to write the representatives of the first two pair sums as
$a+b,a+c$. The third pair sum must lie on the line generated by
$b-c$, since the three pair sums are dependent. The remaining
representative belongs to both $\operatorname{span}(a+b,c)$ and $\operatorname{span}(a+c,b)$. It must be proportional to $a+b+c$ and must also belong
to the span of $a,b-c$, an impossibility over the reals.
The contraction formula now gives at least $8\cdot12/3=32$ bases.

In rank four there are at least nine columns. Ten or more already
give at least eighty bases. With nine, all are distinct. After
contracting one, the eight remaining columns have multiplicities
at most two. If there are singletons there are at least four, since
their number is even and their sum in the binary space is zero
by the even-weight hypothesis. That contraction then has at least
$(4\cdot15+4\cdot12)/3=36$ bases. A contraction with no singleton
means that translation by the contracted column preserves the
original nine columns together with zero. The order of the translation
stabilizer divides both ten and sixteen, so this occurs at most once.
Thus there are at least $(8\cdot36+32)/4=80$ bases in rank four.
In rank five the contraction formula gives $b\ge80m/5$.
\qed\end{proof}

\begin{proof}[counting assertion of Theorem~\ref{endpoint}]
Suppose $|S|\ge 2n+8$ along a sequence with $n\to\infty$. Use the common midpoint $u$ from
Lemma~\ref{antipodal} and translate all points by $-u$. They now lie in
a coset $c+L$ with $2c\in L$. All but $O(\log n)$ have norm at most
one, by averaging squared norms within the pairs. The others have norm
at most $1+O(n^{-1/2})$. Thus the total excess of squared norms above
one is $o(1)$. Any independent subfamily has volume at most $1+o(1)$.
A subfamily of volume at least one therefore has Gram matrix
$I+o(1)$ in operator norm, by the Gram loss bound $o(1)$.

Take one representative up to sign, omitting zero. If $c\in L$ each
basis of these representatives has volume at least one and generates
their integer span, as the index is at most $1+o(1)$. Every representative
has integer coordinates of squared norm at most $1+o(1)$ in that
almost orthonormal basis. Thus we get at most $2n+1$ points, a contradiction. Suppose then $c\notin L$. There is no zero, and distinct
representatives cannot be collinear since each has norm at least
$1/2$ and their differences and sums have norm at least one.

We claim that the nullity, the number of representatives minus
their rank, is at most four for all large $n$. Otherwise, passing to a subsequence,
select an inclusion-minimal subfamily of nullity five. Such a family
exists by taking a basis, adjoining five more vectors, and deleting
redundant positions while retaining nullity five. Write $m=r+5$ for its size, $r$ for its
rank and $\Gamma$ for its integer span. Since $\Gamma\cap L$ has
index two, $\det\Gamma\ge1/2$. Consequently each basis of this
subfamily has index one or two in $\Gamma$.

If a basis has index two, its volume is at least one, so its Gram matrix is $I+o(1)$. Apart from
the basis directions the only possibilities have half-integer
coordinates in this basis, with the same nonempty fractional support
of size $h$ and squared coordinate norm at most $1+o(1)$. Thus
$h\le4$ and each such vector has entries $\pm1/2$ on the support
and zero elsewhere. All representatives belong to $c+L$, so only
an even number of sign changes is allowed between two of them.
Also $h$ is even by doubling. This gives at most $2^{h-2}\le4$
additional directions, a contradiction.

Otherwise, in any basis the column matrix has integer entries
and all maximal minors are $0,\pm1$. Its reduction modulo two
has the same independent sets. The binary kernel has dimension
five and a generator matrix with no zero columns by minimality.
It has the same independent sets as a real kernel matrix, since
the bases of each kernel matrix are complements of the original
bases. Every binary relation lifts to an integral one by solving
in the chosen basis. Its weight is even since the representatives
all map to the nonzero class of order two, and its weight cannot
be two by pairwise independence. Lemma~\ref{lem:xb-binary} yields
at least $16m$ original bases. In particular $m\ge10$ by the rank-four bound
after one contraction. For the matrix $X$ of actual columns
in orthonormal coordinates in their span, Cauchy--Binet gives
\[
 4m\le\det(XX^\top)\le ((m+o(1))/r)^r
 \le (1+o(1))(m/(m-5))^{m-5}.
\]
This is impossible. For $10\le m<40$ direct integer comparison
gives $m^{m-5}<4m(m-5)^{m-5}$, and for $m\ge40$ the last power
is at most $\exp(5)<160$. This proves the claim and hence the upper bound $2(n+4)$.

The translate constructed in Section~\ref{counts} attains $2n+8$.
The centred assertion follows from Theorem~\ref{thm:transition}.
\qed\end{proof}
\subsection{Rigidity at the shifted unit-ball endpoint}\label{rigid}

\begin{proposition}For sufficiently large $n$, a shifted count of $2n+8$ in the unit ball forces the translated lattice to be an orthogonal image of
$L_n+(w,0)$ in \eqref{example}.\end{proposition}

\begin{proof}
Use the same recentering and choose one representative of each
antipodal pair, keeping all unpaired vectors. The preceding argument excludes any subfamily of nullity five
whether or not its rank equals $n$. Thus there are at most $n+4$
representatives. Equality in the point count forces exactly $n+4$
representatives of rank $n$, all paired. Denote the common midpoint by $u$. Every representative
has squared length at most $1-\norm u^2$ after recentering.
Any independent subfamily has volume at least $1/2$ by doubling
one vector and subtracting it from the others.

Suppose first every basis has volume less than one. The integer span
has covolume at least $1/2$, so all bases have index one and the
same volume. Use the same binary representation of the dual matroid,
now of rank four. Remove its zero columns, leaving $m$ elements
of primal rank $m-4$. Their bases have squared volume at least
$1/4$. Thus the number $N$ of bases satisfies
\[
 N\le 4(m/(m-4))^{m-4}
\]
by Cauchy--Binet and the trace bound on the Gram operator.
The rank-four estimates in the preceding proof give $m\ge9$ and
$N\ge80$ for $m=9$, contradicting the display in that case.
Write $\mu_i$ for the parallel multiplicities. Counting ordered
bases by choosing the first independent pair and then two more
elements gives
\[
 N\ge m^2-\sum_i\mu_i^2,
\]
since the last two choices have at least six and four possibilities.
We have $\mu_i\le m-8$ and $\mu_i+\mu_j\le m-6$ for $i\ne j$ by
contraction. Thus if $m\ge11$, either every $\mu_i\le m-9$ and
$N\ge9m$, or one class has size $m-8$ and all others have size at
most two, giving $N\ge16m-80$. Both exceed the upper bound.
This is checked by integer comparison for $11\le m\le24$, and
for $m\ge25$ the upper bound is below $4e^4<225$.

For $m=10$ the upper bound is below $86$. Every class has size
one or two. At most two double classes would give $N\ge86$.
Four are impossible since the two singletons would sum to zero.
With three double classes the four singletons sum to zero, so
their pair sums are three points on one binary projective line. The three
double classes cannot all lie on this line since contraction of
a rank-two flat must leave at least six elements. Contracting
either member of a double class off this line gives a rank-three
configuration of eight elements with at least four singletons.
It has at least $36$ bases by the earlier count, instead of the
$32$ counted by the ordered-pair estimate for this first element.
Thus $N\ge84+2(36-32)/4=86$, again impossible.

There remain five double classes. In the primal rank-six
representation denote the five pairs by $v_i,v'_i$.
The other four pairs span a hyperplane $W_i$, and both members
of pair $i$ lie outside it by duality. After sign changes
$v_i+v'_i\in W_i$ by equality of basis volumes, and this sum
lies also in every other $W_j$. The five normals are independent
by evaluation on the $v_j$, so their common kernel is a line.
The sums agree up to sign, since adjoining any $v'_i$ to the
five $v_j$ gives the same absolute determinant.
Write the common sum as $2b$. It is a nonzero lattice vector, so
$q=\norm b\ge1/2$. By the parallelogram identity each $v_i$ has
projection onto $b^\perp$ of length at most $\sqrt{1-q^2}$. The
six-dimensional basis volume is at most
\[
 2q(1-q^2)^{5/2}\le(3/4)^{5/2}<1/2.
\]
This contradicts the lower bound on every independent subfamily.

Thus there is a basis of volume at least one. Its volume must
equal one, $u=0$, and the basis is orthonormal. Use it as the
coordinate basis. Index one would allow only the basis vectors up to sign. By the index-two case in the preceding argument
the extra representatives are half-integral with the same support,
which must have size four to allow four extra lines. After signs
and permutation one is $h=(1/2,1/2,1/2,1/2,0,\ldots,0)$.
All representatives lie in the same odd coset modulo $L$.
In particular $h-e_i$ belongs to $L$ for every $i$, as does
$2h$. The first four $h-e_i$ are orthonormal and their sum is
$2h$. In these new first four axes, with the remaining axes unchanged,
the vectors $h-e_i$ generate precisely the lattice in
\eqref{example}, of covolume one. Weak stability forces equality
with $L$. Translating by $h$ gives the asserted coset.
\qed\end{proof}

\section{The transition at squared radius \texorpdfstring{$1-\gamma/n$}{1 - gamma/n}}
\label{sec:xb-window}

The normalized maximum admits an explicit limit throughout the
window $B=1-\gamma/n$. Put $\ell=\log 4$, and let $f_0\in(0,1)$
be the unique solution of
\[
 \log(1/f_0)=(\ell-1)(1/f_0-1).
\]
Indeed $\log x/(x-1)$ decreases strictly from one to zero for $x>1$.
Define $C(1)=\ell$. For $0<f<1$ put $D=\ell(1/f-1)$, let
$w>1$ solve $w-1+\log w=D$, and set
\[
 C(f)=
 \begin{cases}
 \ell-\log f,&0<f\le f_0,\\[2pt]
 \displaystyle(\ell+D)\frac{1-1/w+\log w}{D},& f_0<f<1.
 \end{cases}
\]
\begin{theorem}\label{thm:xb-window}
The function $C$ is continuous and strictly decreasing from infinity
to $\ell$. For every fixed $\gamma\ge0$,
\[
 \lim_{n\to\infty}\frac{M_n(1-\gamma/n)}{n}
 =
 \begin{cases}
  2,&0\le\gamma\le\ell,\\
  1+C^{-1}(\gamma),&\gamma>\ell.
 \end{cases}
\]
In particular the second expression equals $1+4e^{-\gamma}$
for $\gamma\ge\ell-\log f_0$.
\end{theorem}

For orientation, $f_0\approx0.187494$ and the second change of
formula occurs at $\gamma\approx3.060303$. Some values of the
limit, rounded to four decimal places, are given below.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$\gamma$ & $1$ & $1.5$ & $2$ & $2.5$ & $3$ & $4$\\
\midrule
$\lim M_n(1-\gamma/n)/n$ & $2.0000$ & $1.8840$ & $1.5318$ & $1.3262$ & $1.1991$ & $1.0733$
\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{Scalar optimization.}
For $0<f<1$ one has
\begin{equation}\label{eq:xb-max}
 C(f)=\max_{t\ge0,\,q\ge0}
 \min\left\{\frac{\ell}{f}-t,\
 \ell-ft+1-q^2+2\log(q+\sqrt{(1-f)t})\right\},
\end{equation}
where $\log 0=-\infty$. To verify this, take
$q(q+\sqrt{(1-f)t})=1$, maximizing the second term for fixed $t$.
With $z=1/q^2\ge1$ this gives
\[
 (1-f)t=z+1/z-2,\qquad
 1-q^2+2\log(q+\sqrt{(1-f)t})=1-1/z+\log z=:G(z).
\]
The two terms meet at $z=w$, with the second smaller for $1\le z<w$.
The derivative of the second term with respect to $z$ is
$(z+1)(1-fz)/((1-f)z^2)$, whereas the first term decreases.
Hence take $z=\min(w,1/f)$. This gives exactly the displayed formula
for $C$ and proves continuity at $f_0$ and at one.

In fact $(1+f)C(f)$ decreases strictly. On the first branch its
derivative is $\ell-\log f-1-1/f<0$, since $\log(1/f)\le1/f-1$
and $\ell<2$. On the second branch $(1+f)C=(2\ell+D)G(w)/D$.
Since $dG/dD=1/w$, its derivative in $D$ is positive precisely when
\[
 D^2>2\ell(wG(w)-D)=2\ell(w-1)\log w,
\]
which follows from $(w-1+\log w)^2\ge4(w-1)\log w$.
As $D$ decreases in $f$, the assertion follows, and so does
strict decrease of $C$ itself.

\paragraph{Upper bound.}
Write $B=1-\gamma/n$. By Theorem~\ref{thm:transition} the upper
limit is at most two. We may work on a subsequence on which $|S|/n$
tends to a limit strictly above one. The proof of
Theorem~\ref{thm:transition} then gives $p$ disjoint pairs $a\pm y_i$
with common midpoint $a$, where $p$ is bounded below by a positive
multiple of $n$ and the $y_i$ have rank $r=p-O(1)$.
For their independent subfamily the squared volume is at least $1/4$.
Consequently $(B-\norm a^2)^r\ge1/4$ and $\norm a=O(n^{-1/2})$.

Here $a$ is the midpoint in the original coordinates.
Returning from the affine span preserves the doubling bound.
Averaging the two original squared norms gives
$\norm{y_i}^2\le B-\norm a^2$.
Translate by $-a$. Each translated vector has double in the lattice,
and all sums and differences are lattice vectors. Take one
representative up to sign, omitting zero. Only the $p$ pairs have
been identified, since any other opposite pair would also have
original sum $2a$ of norm below $1/2$, both before and after projection onto
the affine span (in the corresponding centred coordinates).
Every independent matrix $T$
of $k$ representative columns has volume at least $1/2$ by the
doubling argument. Furthermore,
\[
 \tr(T^\top T)-k\le2\norm a\sqrt k\,\norm{T}_{\rm op}
                  =O(\norm{T}_{\rm op}),
\]
by summing $\norm{a+y}^2\le1$ over its columns $y$.
Its Gram loss is at most $\log4+O(\norm{T}_{\rm op})$ and at least
$\norm{T}_{\rm op}^2-1-\log\norm{T}_{\rm op}^2$. Both its operator
norm and Gram loss are therefore uniformly bounded.
Lemma~\ref{lem:xb-frame} applies, as sums and differences of distinct
representatives have norm at least one. Its bounded-rank remainder
has bounded size by separation. Writing $d$ for the rank of the
representatives, we conclude that $|S|=d+r+O(1)$.

Pass to a further subsequence with $d/n\to\lambda>0$,
$r/d\to f>0$ and $d\norm a^2\to t\ge0$. The paired determinant gives
$f(\gamma\lambda+t)\le\ell$. If $f=1$ this already implies
$\gamma\lambda\le C(1)$. Otherwise extend the $r$ paired columns
to a basis of $d$ representatives. Project the additional $h=d-r$
columns orthogonally off the paired span, obtaining $x_j-a'$,
where $a'$ is the projection of $a$ and $\norm{x_j}^2\le B$.
Put $\bar x=h^{-1}\sum_jx_j$ and $q=\sqrt h\,\norm{\bar x}$.
Change the column coordinates orthogonally, taking the normalized
all-ones direction first. The first new column has norm at most
$q+\sqrt h\,\norm a$, and the remaining squared norms sum to at most
$hB-q^2$. Thus
\[
 \frac14\le (B-\norm a^2)^r
 (q+\sqrt h\,\norm a)^2
 \left(\frac{hB-q^2}{h-1}\right)^{h-1}.
\]
Using $\log z\le z-1$ on the last power shows that $q$ is bounded.
Taking a limit with $q$ convergent gives
$\gamma\lambda\le\ell-ft+1-q^2+2\log(q+\sqrt{(1-f)t})$,
where $q$ now denotes its limit. Hence $\gamma\lambda\le C(f)$.

When $\gamma>\ell$, let $f_*=C^{-1}(\gamma)$. If $f\le f_*$
we have $\lambda(1+f)\le1+f_*$. Otherwise use
$\lambda(1+f)\le C(f)(1+f)/\gamma\le1+f_*$, as required.

\paragraph{Matching lattices.}
Fix $0<f<1$ with $C(f)>\gamma$. Choose maximizing $q,t$ in
\eqref{eq:xb-max} as above, so $q+\sqrt{(1-f)t}=1/q\ge1$.
Put $r=\lfloor fn\rfloor$, $h=n-r$, and let $w$ be the normalized
all-ones vector on the last $h$ coordinates, zero elsewhere.
Set $a=-\sqrt{t/n}\,w$. Let $Y$ be positive definite, acting by
the following scalars on three orthogonal spaces.
\[
\begin{aligned}
 u&=\sqrt{B-t/n} &&\text{on the first }r\text{ coordinates},\\
 v&=\sqrt{(hB-q^2)/(h-1)} &&\text{on }w^\perp\text{ in the last }h\text{ coordinates},\\
 s&=q+\sqrt{ht/n} &&\text{on }\R w .
\end{aligned}
\]
Here $u,v=1+O(1/n)$ and $s\ge v$ for all large $n$.
Indeed $1/q>1$ unless $t=0$, when $q=1$ and $v\le1$.
Use $L=Y D_n$ with $D_n=\{z\in\Z^n:\sum z_i\text{ is even}\}$.
The translate $a+Y(e_1+D_n)$ contains $a\pm Ye_i$ for $i\le r$
and $a+Ye_i$ for $i>r$, each of squared norm $B$.

\paragraph{Verification of weak stability.}
Suppose some nonzero sublattice violates stability along a subsequence.
Let $X$ have integer columns forming a basis of its preimage in $D_n$,
of rank $k$. Since the least singular value of $Y$ is at least
$1-O(1/n)$, we have $\det(X^\top X)=O(1)$. This determinant is at
least two. Indeed, if it were one, Cauchy--Binet would give a single nonzero
maximal minor of magnitude one. All other rows would vanish by
basis exchange, and the column lattice would contain a coordinate
vector, contrary to parity. It follows that $k\to\infty$, since
bounded ranks cannot violate stability.

Choose a nonzero maximal minor. All but $O(1)$ of its rows occur in
every nonzero maximal minor. Indeed, each row that can be omitted
can be exchanged for a row outside the chosen minor, by row basis
exchange. The distinct replacement minors are bounded in number
by $\det(X^\top X)$. For every mandatory row $i$, the other rows
have rank less than $k$, so $e_i$ lies in the column span.
In particular the column lattice has index at least two in the
integer lattice in its span, by parity. Hence $\det(X^\top X)\ge4$.
Let $r',h'$ count the mandatory rows in the first and last blocks.

Put $P=\operatorname{diag}(u^2 I_r,v^2 I_h)$. By Cauchy--Binet,
\[
 \det(X^\top P X)\ge(1-o(1))u^{2r'}v^{2h'}\det(X^\top X),
\]
since every contributing minor has only $O(1)$ additional rows.
Now $Y^2=P+(s^2-v^2)ww^\top$. The determinant lemma gives the extra
factor $1+(s^2-v^2)\norm{\Pi P^{-1/2}w}^2$, where $\Pi$ projects
onto the column span of $P^{1/2}X$. This span contains all mandatory
coordinate directions, so
\[
 \det(X^\top Y^2X)\ge(1-o(1))4u^{2r'}v^{2h'}
         \big(1+(s^2/v^2-1)h'/h\big).
\]
The expression on the right, omitting $1-o(1)$, is minimized at
$r'=r$ and $h'\in\{0,h\}$ by $u\le1$ and concavity of its logarithm
in $h'$. The two endpoint limits are
\[
 4\exp(-f(\gamma+t)),\qquad
 4\exp(-\gamma-ft+1-q^2)(q+\sqrt{(1-f)t})^2 .
\]
Both exceed one by strict feasibility in \eqref{eq:xb-max},
a contradiction. The construction thus gives lower limit at least
$1+f$. Letting $f$ increase to $C^{-1}(\gamma)$ if $\gamma>\ell$
and to one otherwise completes the proof. \qed

\section{Further questions}\label{further}
At squared radius two, Theorem~\ref{count}
and \eqref{example-two} give
\[
 14\le\liminf_{n\to\infty}\frac{M_n(2)-(1+2n^2)}{n}
 \le\limsup_{n\to\infty}\frac{M_n(2)-(1+2n^2)}{n}<\infty.
\]
Does this ratio converge, and is its limit $14$? The same
question makes sense for the centred maximum. For a fixed
nonintegral $B>1$, does $M_n(B)/n^{\lfloor B\rfloor}$ converge?
If so, what is the limit?
Another question is how fast the positive integer $p=p(n)$
may grow while $M_n(p)\sim 2^p\binom np$ continues to hold.

\paragraph{Reproducibility.}
The accompanying file \texttt{check\_counts.py} recomputes the
examples by convolution and checks the numerical comparisons
in the fixed-radius arguments. The file \texttt{check\_growth.py}
certifies the polynomial inequality in Section~\ref{quintic-disk}
and its auxiliary constants by rational arithmetic. These scripts
check only the indicated finite calculations.


\begin{thebibliography}{9}

\bibitem{KLS}
Bizeul, P., Klartag, B., Lehec, J.:
Presenting a proof of the Kannan--Lov\'asz--Simonovits conjecture.
\href{https://arxiv.org/abs/2610.05474}{arXiv:2610.05474} (2026)

\bibitem{BL}
Brascamp, H.J., Lieb, E.H.:
On extensions of the Brunn--Minkowski and Pr\'ekopa--Leindler theorems,
including inequalities for log concave functions, and with an
application to the diffusion equation.
J. Funct. Anal. \textbf{22}, 366--389 (1976)

\bibitem{ERS}
Eisenberg, Y., Regev, O., Stephens-Davidowitz, N.:
A tight reverse Minkowski inequality for the Epstein zeta function.
\href{https://arxiv.org/abs/2201.05201}{arXiv:2201.05201} (2022)

\bibitem{SW}
Laarhoven, T.:
The integer lattice maximizes the covering radius.
\href{https://hexagonmath.org/2612.01886v3}{Hexagon 2612.01886v3} (2026)

\bibitem{LRR}
Letwin, B., Reis, V., Rothvoss, T.:
Strongly log-concave measures and lattices.
\href{https://arxiv.org/abs/2610.29238}{arXiv:2610.29238} (2026)

\bibitem{Liu}
Liu, T.:
A dimension-free central limit theorem for log-concave inner
products via Stein kernels.
\href{https://arxiv.org/abs/2608.27657}{arXiv:2608.27657} (2026)

\bibitem{RSD}
Regev, O., Stephens-Davidowitz, N.:
A reverse Minkowski theorem.
\href{https://doi.org/10.4007/annals.2024.199.1.1}{Ann. Math.
\textbf{199}(1), 1--49 (2024)}

\bibitem{integral}
Regev, O., Stephens-Davidowitz, N.:
A simple proof of a reverse Minkowski theorem for integral lattices.
\href{https://arxiv.org/abs/2306.03697}{arXiv:2306.03697} (2023)

\end{thebibliography}
\end{document}